\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,array,amsmath,amssymb,amsthm,booktabs,graphicx,xcolor}
\usepackage[letterpaper,left=1in,right=1in,top=.95in,bottom=.95in,headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{microtype,fancyhdr,titlesec,enumitem,caption,tikz,needspace,placeins}
\usetikzlibrary{arrows.meta}
\usepackage[unicode]{hyperref}
\definecolor{navy}{HTML}{132E46}
\definecolor{sea}{HTML}{006E69}
\definecolor{muted}{HTML}{425E73}
\definecolor{ice}{HTML}{E8F2F4}
\definecolor{rust}{HTML}{A74712}
\hypersetup{pdftitle={Cram is PSPACE-complete from a given position},
pdfauthor={Mark Steere},pdfkeywords={with assistance from GPT 6.3 Astra and Claude Fable 5.2},pdfsubject={Connected Cram positions on reachable square boards},
colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\PS}{\textsf{PSPACE}}
\newcommand{\lname}[1]{\texttt{#1}}
\titleformat{\section}{\Large\bfseries\color{navy}}{\thesection}{.62em}{}
\titleformat{\subsection}{\large\bfseries\color{navy}}{\thesubsection}{.58em}{}
\titleformat{\paragraph}[runin]{\bfseries\color{navy}}{}{0pt}{}
\titlespacing*{\section}{0pt}{15pt plus 2pt minus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{11pt plus 1pt minus 2pt}{5pt}
\titlespacing*{\paragraph}{0pt}{7pt plus 1pt minus 1pt}{.5em}
\setlist{itemsep=2pt,parsep=0pt,topsep=4pt,leftmargin=1.9em}
\begin{document}
\thispagestyle{plain}
\noindent{\footnotesize\sffamily\bfseries\color{sea}30 DECEMBER 2026\hfill VERSION 1.0}\par
\vspace{7pt}
\noindent{\fontsize{24}{27}\selectfont\bfseries\color{navy}
Cram is PSPACE-complete\\from a given position\par}
\vspace{5pt}
\noindent{\large Mark Steere}\par
\vspace{1pt}
\noindent{\normalsize\color{muted}with assistance from GPT 6.3 Astra and Claude Fable 5.2}\par
\vspace{8pt}
\noindent\textbf{Abstract.}
We prove that deciding the winner of impartial normal-play Cram from
a given position is \PS-complete.  The reduction produces an even-sided
square on which all free squares are connected.  For each prescribed setup parity, the
reduction supplies a matching that realizes it from the empty board.  The free
squares can remain connected after every setup move.  The resulting
Sprague--Grundy value is exactly 2 for a true quantified formula and
0 for a false one.  A network built around 17-square cores simulates
directed vertex Geography.  The simulation accounts for moves anywhere on the board,
including moves that initiate a second path.  We give a Lean~4
formalization of the reduction and the complexity result.

\section{The problem}\label{sec:problem}
In Cram a move covers any two free squares sharing a side with one
domino.  Either player may use either orientation.  The player unable
to move loses.  A position specifies which squares are free, and the
question is whether the next player can force a win.

The distinction between an empty board and a given position is
substantial.  On an empty even-sided square the second player wins by
rotating the preceding move through $180^\circ$ about the center~\cite{WW}.
A domino and its image are disjoint, since the rotation changes both
coordinates of every square.  Allowing a legal initial sequence of
moves on the same board changes the complexity of the question.

\begin{theorem}\label{th:main}
Deciding whether the next player wins an explicitly given Cram
position is \PS-complete under polynomial-time many-one reductions.
For each language $A\in\PS$ and each $\pi\in\{0,1\}$, there are
functions $f,f_{\rm ax},f_{\rm dir}$ on words such that both $f(x)$ and the concatenation
$f(x)f_{\rm ax}(x)f_{\rm dir}(x)$ are computable in polynomial time.  For every input $x$
the following hold.
\begin{enumerate}
\item The board $f(x)$ is a square of positive even side length.
Its free squares form a single nonempty component under side adjacency.
\item The two direction maps $f_{\rm ax}(x)$ and $f_{\rm dir}(x)$ specify a domino matching
of all covered squares.  These dominoes admit an order of play from
the empty board that keeps the free squares connected after every move.
\item Every legal setup reaching $f(x)$ has length congruent to
$\pi$ modulo two.
\item The Sprague--Grundy value of $f(x)$ is $2$ if $x\in A$ and $0$
otherwise.  Thus the next player wins exactly when $x\in A$.
\end{enumerate}
\end{theorem}

Only legality is required during setup.  From the supplied position
onward, the players compete under the ordinary rules of Cram.
They may disconnect the free squares.

The number of covered squares fixes the number of setup moves.
To offer both choices of player on turn, the construction gives
two positions on boards of the same size, with the same game value.
Only the starting unit changes.  The outcome on an initially empty
odd-by-odd rectangle is a separate question.

\newpage

\subsection{Background and proof strategy}

Demaine and Hearn~\cite[Section~4.11]{DH} discuss the complexity of
Cram on general boards.  Burke, Ferland, and Teng~\cite[Section~5.2]{BFT}
discuss the same issue for positions with dominoes already placed.
Cram is Arc Kayles on an induced subgraph of the square lattice.
Vertices are free squares, and each move removes the endpoints of
one edge~\cite{H}.  Bonnet~\cite{B} proved \PS-completeness for
general graphs.  Steere~\cite{S} treated planar bipartite graphs.
The lattice creates a move wherever two paths come within one grid
step.  Reachability also requires a tiling of the complement.

In the directed game of Geography, a token traces a path that
records choices for a quantified Boolean formula $\Phi$.  The first
player tries to falsify $\Phi$.  The second tries to verify it.
The passage to Cram reverses the outcome.
\[
\begin{aligned}
 \Phi\text{ is true}
 &\iff W(s,\varnothing)\text{ is false in the signed array}\\
 &\iff \text{the player at the starting site loses Geography}\\
 &\iff \text{the Cram position has value }2.
\end{aligned}
\]
Proposition~\ref{prop:array} proves the first equivalence.
Preserving path parity gives the second in Proposition~\ref{prop:realization}.
The starting site has code $2$ for a Geography loss and $0$ for a win.
With baseline zero, Lemma~\ref{lem:simulation} gives this code as the Cram
value, even when a player moves far from the token.

For $n$ variables and $m$ clauses after normalization, the square
has side $N=2{,}288(3n+m+5)$.  Two variables and one clause give
side $27{,}456$.  Figure~\ref{fig:scales} shows where the factor
$2{,}288=11\cdot208$ comes from.

\begin{figure}[htb]
\centering
\includegraphics[width=.99\linewidth]{Scales.pdf}
\caption{The panel in (a) has $11\times11$ units.  Its highlighted unit
in (b) has $208\times208$ squares.  The outlined region contains the
17-square core shown in (c).}
\label{fig:scales}
\end{figure}

\subsection{Encoding and the upper bound}\label{sec:upper}

Write a board of width $a$ and height $b$ as
$1^a0\,1^b0\,w$, where $a,b>0$, $|w|=ab$, and bit $ay+x$ of $w$
is 1 just when square $(x,y)$ is free.  Coordinates and bit indices
start at zero.  The winner language accepts exactly those well-formed
boards on which the next player can win.  The direction maps are
absent from the input.

Depth-first search stores a bitmap and move index at each of at most
$\lfloor ab/2\rfloor+1$ levels, using polynomial space.  A position wins
if it has a losing child, and only then.  Its Sprague--Grundy value
is the least nonnegative integer missing from its children's values,
their mex~\cite[Equation~(1)]{BFT}.  A terminal position has value zero.
By induction, the next player wins exactly when the value is nonzero.

\section{A quantified formula as a planar array}\label{sec:formula}

A path in a directed graph records a Boolean assignment.  To test a
literal we direct the path back toward the vertex that records the
corresponding choice.  Whether the last step is legal tells us
whether the literal is true.

\subsection{The input and the path recurrence}

Let $n$ be even and consider a sentence
\begin{equation}\label{eq:array-source}
 \Phi=\forall x_0\,\exists x_1\,\cdots\,\forall x_{n-2}\,\exists x_{n-1}
       \ \bigwedge_{j=0}^{m-1} C_j .
\end{equation}
A literal is specified by $(v,p)$, with $0\le v<n$ and $p\in\{0,1\}$.
It is true exactly when $x_v=p$.  The bit $h(j,v,p)$ indicates whether
this literal occurs in $C_j$.  Both polarities may occur in one clause.
For $n=0$ the prefix is empty.

Truth for this form of quantified CNF is \PS-hard by reduction from
true quantified Boolean formulas~\cite[Theorem~8.9]{Sipser}.  Rename
bound variables, push negations inward, and move quantifiers to the
front.  Convert the matrix to CNF by appending existentially quantified
gate variables and clauses that enforce the gate values and require a
true output.  A complete assignment to the original variables extends
to a satisfying assignment precisely when it satisfies the original
matrix.  Inserting unused variables makes the prefix alternate, starting
universally and ending existentially.  These operations take polynomial time.

The formal proof uses the machine-level hardness theorem
\texttt{signedCNF\_hard}.  Its target language encodes the sentence
with header $1^{2n}0\,1^m0$ followed by $m$ rows of width $2n$, with
$h(j,v,p)$ in column $2v+p$ of row $j$.  The initial run of ones
has length four times the number of universal--existential pairs.
We replace an empty conjunction by a true sentence with $n=2$ and
one clause containing all four literals.  A malformed word gives the
same prefix with one empty clause.  Henceforth $m\ge 1$.

\paragraph{Directed vertex Geography.}
A token starts at $s$.  Players alternate moving it along a directed
arc to a vertex it has never occupied.  The player unable to move
loses~\cite{BFT}.  For $x\notin U$, let $W(x,U)$ mean that the player
to move at $x$ wins when $U$ is the set of previously visited vertices.

A signed edge $x\xrightarrow{d}y$ represents a directed path of positive
length whose internal vertices are private to the path and offer no choice.  Its sign $d$ is 0
for an even number of arcs and 1 for an odd number.  Put $\epsilon_0(q)=q$ and $\epsilon_1(q)=\neg q$.  On a finite
graph define the Boolean value
\begin{equation}\label{eq:signed-array}
 W(x,U)=[x\in U]\ \lor\
 \bigvee_{x\xrightarrow{d}y}\epsilon_d\bigl(W(y,U\cup\{x\})\bigr).
\end{equation}
If $x\in U$, we return true immediately.  This is a convention
for evaluating blocked targets.  Otherwise the recursion decreases the
number of unused vertices, and a fresh sink has value false.

To see why the convention works, consider a path of length $k$ to
a visited destination.  Only $k-1$ moves are available.  The path wins
for its initiator exactly when $k$ is even, which agrees with
$\epsilon_d(\mathrm{true})$.  In particular a single arc to a visited
vertex gives no winning option.

\begin{lemma}[Forced paths]\label{lem:array-compress}
Replacing a signed edge by a directed path of the same total sign
preserves $W$ at the old vertices for any initial set of marked old
vertices, provided each internal vertex is new and has exactly one incoming
arc and one outgoing arc, both on the path.  Total sign means the sum of the edge bits modulo two.
\end{lemma}
\begin{proof}
On the first traversal from a fresh source, all internal vertices
are fresh.  Each contributes just one term to the recurrence, and the
successive $\epsilon_d$ compose by addition modulo two.

At the endpoint we can forget the marks on the internal vertices in
reverse order.  Each has only one predecessor, which is still marked
when we remove the mark.  No continuation from the endpoint can test
that vertex, since evaluation stops at its marked predecessor.  The
endpoint thus has the same value as with just the old source added to
the old marked set, even if the endpoint itself is marked.  Induction
on the number of fresh old vertices gives the assertion.
\end{proof}

\subsection{Recording choices and asking about clauses}\label{sec:array-choices}

Figure~\ref{fig:array} shows the route for a two-variable example.
Call the first player the falsifier and the second the verifier.
The falsifier chooses the universal variables and the verifier the
existential ones.  At each clause the verifier names a polarity,
claiming that some literal of that polarity is true.  The falsifier
either passes to the next clause or challenges.  Passing on every
clause leaves the falsifier with no move at the terminal vertex.

\begin{figure}[htb]
\centering
\includegraphics[width=.95\linewidth]{Array.pdf}
\caption{The panel array for $\forall x_0\,\exists x_1\,(x_1)$.  Follow the center upward, then scan outward.  The highlighted crossing permits a turn toward the stored choice of $x_1$.  Each box is a panel of $11\times11$ grid positions.  Arrows mark the directions between panels.  Edge signs and square padding are suppressed.}
\label{fig:array}
\end{figure}

On a challenge the verifier scans outward and can turn at any
occurrence of the chosen polarity.  The return path tests the stored
choice for that variable.  A true literal blocks the last step and
leaves the falsifier unable to move.  For instance, in
Figure~\ref{fig:array}, setting $x_1=1$ lets the verifier answer a
challenge by turning at the highlighted crossing.

The graph has a source $s$ and, for each variable, a fork $\mathsf{F}_v$,
two marks $\mathsf{L}_{v,0},\mathsf{L}_{v,1}$, and a join $\mathsf{J}_v$.  Its clause entries are
$\mathsf{R}_0,\ldots,\mathsf{R}_m$.  Use $\mathsf{F}_n$ as a second name for $\mathsf{R}_0$.  For each
$v<n$ and $p\in\{0,1\}$, the assignment part is
\[
  s\xrightarrow{0}\mathsf{F}_0,\qquad
  \mathsf{F}_v\xrightarrow{1}\mathsf{L}_{v,p}\xrightarrow{1}\mathsf{J}_v
          \xrightarrow{1}\mathsf{F}_{v+1}.
\]
The edge from $s$ is included once, also when $n=0$.  The first fork
belongs to the falsifier when $n>0$, and the three odd edges between
successive forks alternate control.

An assignment $a$ visits all joins and exactly the marks $\mathsf{L}_{v,a_v}$.  A later query of $\mathsf{L}_{v,p}$ returns $[a_v=p]$.
For a visited mark this follows from the first disjunct of
the recurrence~\eqref{eq:signed-array}.  For an unvisited mark the sole option is an
odd edge to the visited join, hence false.

Each clause $j<m$ has a selector $\mathsf{K}_j$, two side vertices $\mathsf{Q}_{j,p}$,
and a common tail $\mathsf{T}_j$.  Let $\mathsf{X}_{j,p}(k)$ denote the beginning of a
horizontal scan in the order $k-1,\ldots,0$.  Add
\[
 \begin{aligned}
 \mathsf{R}_j&\xrightarrow{1}\mathsf{K}_j\xrightarrow{1}\mathsf{Q}_{j,p},
 & \mathsf{Q}_{j,p}&\xrightarrow{1}\mathsf{X}_{j,p}(n),\\
 \mathsf{Q}_{j,p}&\xrightarrow{0}\mathsf{T}_j\xrightarrow{0}\mathsf{R}_{j+1}.
 \end{aligned}
\]
The edges out of $\mathsf{R}_j$ and $\mathsf{T}_j$ are independent of $p$.
The terminal entry $\mathsf{R}_m$ is a sink.  The verifier chooses $p$ at
$\mathsf{K}_j$.  At $\mathsf{Q}_{j,p}$ the falsifier challenges via $\mathsf{X}_{j,p}(n)$ or
passes via $\mathsf{T}_j$.  The two scans run away from the central column,
one for each polarity.

\subsection{An eight-vertex crossing}\label{sec:array-cross}

A scan may have to cross a return path to a different mark.
For each $(j,v,p)$ create a separate copy of $\mathsf{S},\mathsf{A},\mathsf{B},\mathsf{M},\mathsf{D},\mathsf{G},\mathsf{H},\mathsf{P}$.
Let $\mathsf{Y}_{v,p}(j)$ be the start of a return path that visits the
crossings in clause rows $j-1,\ldots,0$ before reaching $\mathsf{L}_{v,p}$.
The two families of paths satisfy
\[
\begin{array}{ll}
 \mathsf{X}_{j,p}(0)=\text{a private sink for }(j,p),&
 \mathsf{X}_{j,p}(v+1)=\mathsf{S}_{j,v,p},\\
 \mathsf{Y}_{v,p}(0)=\mathsf{L}_{v,p},&
 \mathsf{Y}_{v,p}(j+1)=\mathsf{B}_{j,v,p}.
\end{array}
\]
Within a copy abbreviate $\mathsf{X}_{j,p}(v)$ to $\mathsf{X}$ and $\mathsf{Y}_{v,p}(j)$ to $\mathsf{Y}$.
The labels in the following table are local to that copy.
\begin{center}
\begin{minipage}{.49\linewidth}
\centering
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cll@{}}
\toprule
Vertex & Even arcs to & Odd arcs to\\
\midrule
$\mathsf{S}$ & $\mathsf{A}$, also $\mathsf{P}$ if $h=1$ & \\
$\mathsf{A},\mathsf{B}$ & & $\mathsf{M}$\\
$\mathsf{M}$ & $\mathsf{D}$ & \\
$\mathsf{D}$ & & $\mathsf{G},\mathsf{H}$\\
$\mathsf{G}$ & $\mathsf{B},\mathsf{X}$ & \\
$\mathsf{H}$ & $\mathsf{A},\mathsf{P}$ & \\
$\mathsf{P}$ & $\mathsf{Y}$ & \\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}{.49\linewidth}
\centering
\begin{tikzpicture}[x=0.665cm,y=0.615cm,>=Stealth,
  every node/.style={font=\small}, 
  part/.style={draw=navy,fill=ice,inner sep=0pt,circle,minimum size=14.1pt,text=navy},
  even/.style={->,line width=.72pt,draw=sea},
  odd/.style={->,line width=.72pt,draw=navy,dash pattern=on 2pt off 1pt}]
\foreach \n/\x/\y in {S/0/0,A/1.43/0,M/3/0,D/4.5/0,G/6/0,B/4.5/1.75,H/4.5/-1.7,P/4.5/-3.2}
  \node[part] (\n) at (\x,\y) {$\mathsf{\n}$};
\node (X) at (7.6,0) {$\mathsf{X}$};
\node (Y) at (4.5,-4.6) {$\mathsf{Y}$};
\draw[even] (S)--(A);
\draw[odd] (A)--(M);
\draw[odd] (B)-|(M);
\draw[even] (M)--(D);
\draw[odd] (D)--(G);
\draw[odd] (D)--(H);
\draw[even] (G)|-(B);
\draw[even] (G)--(X);
\draw[even] (H)-|(A);
\draw[even] (H)--(P);
\draw[even] (P)--(Y);
\draw[->,draw=rust,line width=.85pt] (S)|- node[pos=.76,above,font=\footnotesize,text=rust] {$h=1$} (P);
\end{tikzpicture}
\end{minipage}
\end{center}
Here $h=h(j,v,p)$.  Solid arrows denote even paths and dashed arrows denote odd paths.  The lower route from $\mathsf{S}$ to $\mathsf{P}$ exists only for a literal present in the clause.

\begin{lemma}[Passage through a crossing]\label{lem:array-cross}
Suppose none of the eight vertices except possibly $\mathsf{S}$ is marked in
$U$.  Then
\[
\begin{aligned}
 W(\mathsf{A},U)&= W(\mathsf{X},U\cup\{\mathsf{A},\mathsf{M},\mathsf{D},\mathsf{G}\}),\\
 W(\mathsf{B},U)&= W(\mathsf{P},U\cup\{\mathsf{B},\mathsf{M},\mathsf{D},\mathsf{H}\}).
\end{aligned}
\]
\end{lemma}
\begin{proof}
Entering at $\mathsf{A}$, the path reaches $\mathsf{D}$ through $\mathsf{M}$, with one negation.
At $\mathsf{D}$ the two outgoing edges are odd.  Thus the value back at $\mathsf{A}$ is
the conjunction of the values at $\mathsf{G}$ and $\mathsf{H}$, both evaluated with
$\mathsf{A},\mathsf{M},\mathsf{D}$ marked.  At $\mathsf{H}$ the even edge to $\mathsf{A}$ gives true.  At $\mathsf{G}$ the
even edge to $\mathsf{B}$ gives false, since $\mathsf{B}$ is fresh and has only an odd
edge to the marked $\mathsf{M}$.  The other option at $\mathsf{G}$ gives the first
identity.  On entry at $\mathsf{B}$ the same conjunction occurs, now with
$\mathsf{B},\mathsf{M},\mathsf{D}$ marked.  The edge from $\mathsf{G}$ to $\mathsf{B}$ gives true.  At $\mathsf{H}$ the
option to $\mathsf{A}$ gives false because $\mathsf{M}$ is marked.  This leaves exactly
the option to $\mathsf{P}$ in the second identity.
\end{proof}

The marked sets in these identities matter.  The equalities require
no assumption about the value at the unused exit, even if a later
continuation could return to the crossing.

\begin{lemma}[Reading the matrix]\label{lem:array-read}
With the assignment marks and joins as above, the return
$\mathsf{Y}_{v,p}(j)$ has value $[a_v=p]$ whenever its $j$ crossings are fresh.
The scan $\mathsf{X}_{j,p}(k)$ has value
\begin{equation}\label{eq:array-scan}
 \bigvee_{v<k}\bigl(h(j,v,p)\land[a_v=p]\bigr)
\end{equation}
whenever its sink and the crossings of polarity $p$ in rows $0$ through
$j$ and columns $v<k$ are fresh.
\end{lemma}
\begin{proof}
Induct on $j$ for the first assertion, using the query of $\mathsf{L}_{v,p}$
as the base case.  At each vertical entry $\mathsf{B}$, the crossing lemma
leads to $\mathsf{P}$, whose even edge continues to the next return.  Only the
current crossing acquires marks.  For the horizontal assertion induct
on $k$.  At zero the fresh sink gives false.  At $\mathsf{S}$ for $v=k-1$ the
even edge to $\mathsf{A}$ gives the shorter scan by the first crossing identity.
If $h(j,v,p)=1$, the extra even edge to $\mathsf{P}$ gives the return to the
mark of variable $v$.  The shorter scan uses strictly smaller variable
indices, and the return uses strictly smaller row indices in column
$v$.  Both meet their respective freshness hypotheses.
Taking the disjunction proves the scan formula~\eqref{eq:array-scan}.
\end{proof}

Write $q_p$ for the disjunction~\eqref{eq:array-scan} at $k=n$ and $c$ for the value of
the next clause entry after passing through $\mathsf{T}_j$.  During a sequence
of skipped clauses no crossing or sink acquires a mark.  Backward
induction from $\mathsf{R}_m$ applies with every later selector fresh
and with the same assignment.  The value at $\mathsf{Q}_{j,p}$ is
$\neg q_p\lor c$.  The two odd steps through $\mathsf{K}_j$ make the value at
$\mathsf{R}_j$ equal to
\[
 (\neg q_0\lor c)\land(\neg q_1\lor c)
   = \neg(q_0\lor q_1)\lor c .
\]
It follows that $W$ at $\mathsf{R}_0$ is true exactly when some clause is false.

Each choice at a fresh $\mathsf{F}_v$ takes three odd steps.  Its value is
the negation of the value at $\mathsf{F}_{v+1}$
with $x_v=p$ recorded.  Let $\Phi_v$ be the remaining quantified
sentence under the assignment already made.  At $v=n$ the entry value
is $\neg\Phi_n$.  Inducting downwards, the value at $\mathsf{F}_v$ is
$\neg\Phi_v$ for even $v$ and $\Phi_v$ for odd $v$.  Indeed, the two
steps of this induction are $\bigvee_p\neg\Phi_{v+1}(p)$ at a
universal quantifier and $\bigvee_p\Phi_{v+1}(p)$ at an existential
quantifier.  The initial edge is even, giving
\begin{equation}\label{eq:array-truth}
 W(s,\varnothing)=\neg\Phi .
\end{equation}

\subsection{A grid of fixed panels}

We now give a drawing that uses only nearest-neighbor links of a
square lattice.  Each lattice position is called a \emph{unit}.  A
\emph{panel} consists of $11\times 11$ units.  Coordinates increase
east and north.  An occupied unit requests an input $I$ on the side of
each incoming link, an output $O_b$ on the side of each outgoing link,
and a blank on every unused side.  The sign of a link from $O_b$ is
$1-b$.  This choice of sign makes $b$ the parity of the number of
internal vertices in the corresponding path.

\begin{proposition}\label{prop:array}
For each normalized input there is an array of $(2n+3)$ by $(n+m+2)$
panels drawn from 21 fixed patterns.  The directed links match at both
ends, the underlying undirected graph on all occupied units is
connected, and the possible pairs of incoming and outgoing degrees
are
\[
 (0,1),\quad(1,0),\quad(1,1),\quad(1,2),\quad(2,1).
\]
The only occupied unit without an input is $s$.  For the signed graph
of units, $W(s,\varnothing)$ holds precisely when $\Phi$ is false.
\end{proposition}

\begin{proof}
Use central column $n+1$.  The two wings have columns
\[
  c_0(v)=v+1,\qquad c_1(v)=2n+1-v\qquad(0\le v<n),
\]
and outer columns $0$ and $2n+2$.  On both wings a scan moving outward
encounters the indices $n-1,\ldots,0$ in that order.  Place $s$ in the
center of row $0$.  At the center of row $r+1$, for $0\le r<n$, place
the assignment panel for variable $r$.  At column $c_p(v)$ in this row
place
\[
\begin{cases}
 \text{a vertical return directed south},&v<r,\\
 \text{a turn from the north toward the center},&v=r,\\
 \text{a horizontal return toward the center},&v>r.
\end{cases}
\]
A path descending column $c_p(v)$ from the clause area arrives at
the mark $\mathsf{L}_{v,p}$.

In row $n+1+j$ place the clause selector at the center, the crossing
$(j,v,p)$ in column $c_p(v)$, and the scan sinks in the outer columns.
Omit a crossing's northern input when $j=m-1$.  The only occupied
panel in row $n+m+1$ is the central terminal $\mathsf{R}_m$.  All unspecified
panels are blank.  If $n=0$, each scan goes immediately to its sink.

The blank, source, terminal, assignment, and selector give five
patterns.  The three returns and the scan sink each have two
orientations.  The remaining eight patterns are crossings determined
by $p$, $h(j,v,p)$, and the last-row flag.

Here are explicit routes within the panels.  Use coordinates $0$ to
$10$ on each axis, with ports at the side midpoints.  A straight
segment uses all successive lattice links along it.  Join corresponding
ports of neighboring panels by one link.  All links on a route
subdividing a logical edge have bit $d=0$ except that the first link
has the logical edge's bit.  The rule continues across panel boundaries.  In particular, the outgoing request on the first link is
$O_{1-d}$ and subsequent links use $O_1$.

The source, terminal, and scan sinks lie at $(5,5)$ in their panels.
Join each to its specified port by a straight segment.  The return
panels use the central row or column, turning at $(5,5)$ when needed.
For the assignment and selector panels put $u_0=2$, $u_1=8$.
The table gives the vertices and bends in
Figure~\ref{fig:panels}(a) and (b).  Edges between aligned endpoints
are straight.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
 & Assignment & Selector\\
\midrule
South input to & $\mathsf{F}_v=(5,2)$ & $\mathsf{R}_j=(5,1)$, then $\mathsf{K}_j=(5,3)$\\
Branch to & $\mathsf{L}_{v,p}=(u_p,5)$ & $\mathsf{Q}_{j,p}=(u_p,5)$\\
Branch bend & $(u_p,2)$ & $(u_p,3)$\\
Side port & enters $\mathsf{L}_{v,p}$ & leaves $\mathsf{Q}_{j,p}$\\
Merge at & $\mathsf{J}_v=(5,8)$ & $\mathsf{T}_j=(5,8)$\\
Merge bend & $(u_p,8)$ & $(u_p,8)$\\
North output from & $\mathsf{J}_v$ & $\mathsf{T}_j$\\
\bottomrule
\end{tabular}
\end{center}

For $p=1$ the crossing in Figure~\ref{fig:panels}(c) has coordinates
\[
\begin{array}{c|cccccccc}
 & \mathsf{S}&\mathsf{A}&\mathsf{B}&\mathsf{M}&\mathsf{D}&\mathsf{G}&\mathsf{H}&\mathsf{P}\\ \hline
 (x,y)&(2,5)&(3,5)&(6,7)&(5,5)&(6,5)&(8,5)&(6,3)&(6,2).
\end{array}
\]
The west input leads into $\mathsf{S}$ and $\mathsf{G}$ exits east.  Use the following
bends in travel order and straight segments for all other edges.
For $p=0$ reflect the entire drawing by $x\mapsto 10-x$.
\begin{center}
\small
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
Path & Bends & Path & Bends\\
\midrule
North to $\mathsf{B}$ & $(5,8),(6,8)$ & $\mathsf{B}$ to $\mathsf{M}$ & $(5,7)$\\
$\mathsf{G}$ to $\mathsf{B}$ & $(8,7)$ & $\mathsf{H}$ to $\mathsf{A}$ & $(3,3)$\\
$\mathsf{P}$ to south & $(6,1),(5,1)$ & $\mathsf{S}$ to $\mathsf{P}$ if present & $(2,2)$\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[htb]
\centering
\includegraphics[width=\linewidth]{Panels.pdf}
\caption{Three $11\times 11$ panels.  The assignment (a) records a
choice, the selector (b) initiates a challenge or a pass, and the
crossing (c) allows a turn for $p=1$ and $h=1$.  The northern input
in (c) is present except in the last clause row.  A link with
output bit $b$ has sign $d=1-b$.}
\label{fig:panels}
\end{figure}

These segments intersect only at the prescribed common endpoints.
For instance the optional route from $\mathsf{S}$ descends at $x=2$ and then
runs east at $y=2$, outside the return from $\mathsf{H}$ to $\mathsf{A}$.  Every route
leaving a panel meets the corresponding input at the next side
midpoint.  All intermediate units have a single predecessor and a
single successor.  The remaining degrees follow directly from the
edge lists.  At this stage two adjacent units are linked only where a
route specifies a link.  Realizing this distinction by actual free
squares is a separate geometric requirement.

Ignoring directions, the central column is connected.  Every crossing
joins the horizontal scan through its panel, and each nonblank panel
of a variable row lies on a return to a mark.  All occupied units
belong to the same component.  Compressing the subdivided edges by
Lemma~\ref{lem:array-compress} gives exactly the graph of
Sections~\ref{sec:array-choices} and~\ref{sec:array-cross}, with the
same signs.  The identity~\eqref{eq:array-truth} gives the claim about
$W$.
\end{proof}

\FloatBarrier
\section{A site network that simulates Geography}\label{sec:simulation}

The simulation relates the value of a Cram position to the winner of
Geography.  No move-by-move correspondence is required.  A player can
open a second route while the first is still in use, or play in a part
of the board that neither route can reach.  Our main tool is a reply
that restores a specified Grundy value even when the intervening
position is difficult to evaluate.

\subsection{Sites and wires}

A \emph{site} is a copy of one of the four graphs in
Figure~\ref{fig:sites}.  A \emph{mask} is the set of vertices still
free in that copy.  We also use the name of a graph for its full mask.
The core $F$ has inputs $p_0=0$ and $p_1=14$ and output 7.
Each auxiliary graph $H_0$, $H_1$, or $H_2$ has output 0 and no inputs.
We also use the mask $H_2^-$ obtained by omitting vertex 14 of $H_2$.

\begin{figure}[htb]
\centering
\includegraphics[width=.93\linewidth]{Sites.pdf}
\caption{The core $F$ in (a) and the auxiliary graphs $H_0$, $H_1$, and
$H_2$ in (b)--(d).  Two vertices are adjacent exactly when their squares
share a side.  Green marks the inputs, and orange marks each output.
Removing the white square 14 in (d) gives $H_2^-$.}
\label{fig:sites}
\end{figure}

Take any finite collection of sites with wires $i\xrightarrow{u}j$,
where $i\ne j$, $j$ is a core, and $u\in\{0,1\}$.  A wire adds the
undirected edge between the output of $i$ and input $p_u$ of $j$.
Its arrow records the roles of the endpoints.  An internal move deletes
the two free ends of an edge in a site.  A wire move deletes the two
free ends of the wire.  These are all the moves.

Write $\mathcal I(\mu)$ for the masks obtainable from $\mu$ by one
internal move, called its \emph{internal followers}.  The isolated
Grundy value of $\mu$ is
\[
 g(\mu)=\operatorname{mex}\{g(\nu):\nu\in \mathcal I(\mu)\}.
\]
Write $o(\mu)$ and $e_u(\mu)$ for
deletion of the output and input $p_u$, respectively, when present.
A single deletion describes one end of a wire move.  The full core
is called \emph{fresh}.  Define four masks by
\[
 X_u=F\setminus\{p_u\},\qquad
 Y_0=X_0\setminus\{11,12\},\qquad
 Y_1=X_1\setminus\{1,2\}.
\]
We call $X_u$ and $Y_u$ token masks and $X_u\to Y_u$ a pivot.
The token describes the free squares and imposes no additional rule.
Figure~\ref{fig:pivot} shows a pivot in a network of two cores.

\begin{figure}[htb]
\centering
\includegraphics[width=.99\linewidth]{Pivot.pdf}
\caption{Two cores with a single wire.  In (a) the left core has mask
$X_0$ and the right core is fresh.  Covering squares 11 and 12 in orange
leaves $Y_0$ in (b).  The green pair remains a legal wire move.}
\label{fig:pivot}
\end{figure}

\subsection{Finite calculations inside a site}

Three classes of masks allow us to control moves away from the token.
The passive class $\mathcal P$ covers attachments and sites that the token has
left.  These sites can still have legal moves.  The good class $\mathcal G$
includes the passive masks and the fresh core.  The exceptional class
$\mathcal W$ lets us handle one disturbed site, for example when a player moves
inside a fresh core.

Write $\oplus$ for bitwise exclusive-or (XOR).  For a class $\mathcal R$ of masks
and an integer $r\geq 0$, put
\[
 E_{\mathcal R}(\nu,r)\iff
 \bigl(\nu\in \mathcal R\text{ and }g(\nu)\ne r\bigr)
 \ \lor\
 \bigl(\exists \kappa\in \mathcal I(\nu)\cap \mathcal R,\ g(\kappa)=r\bigr).
\]
The alternatives will exclude the value $r$ locally, either by direct
evaluation or by a reply.  Say that $\mu$ meets the internal conditions
for $\mathcal R$ if
\begin{align*}
 &E_{\mathcal R}(\nu,g(\mu))\quad\text{for every }\nu\in \mathcal I(\mu),\\
 &\{0,\ldots,g(\mu)-1\}\subseteq\{g(\nu):\nu\in \mathcal I(\mu)\cap \mathcal R\}.
\end{align*}
The left-hand set in the second line is empty if $g(\mu)=0$.

For the core, include $\mu$ in each class $\mathcal R$ exactly when it meets the
internal conditions for $\mathcal R$ and the corresponding row below.
Write $r=g(\mu)$.  Test deletions only when defined, for every available
input and every $h\in\{1,3\}$.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$\mathcal R$ & Output deletion & Input deletion \\
\midrule
$\mathcal P$ & $o(\mu)\in \mathcal P,\quad g(o(\mu))=r\oplus 1$
    & $e_u(\mu)\in \mathcal P,\quad g(e_u(\mu))=r$ \\
$\mathcal G$ & $o(\mu)\in \mathcal G,\quad g(o(\mu))=r\oplus 1$
    & $E_{\mathcal G}(e_u(\mu),r\oplus h)$ \\
$\mathcal W$ & $o(\mu)\in \mathcal W,\quad g(o(\mu))\oplus r\in\{1,3\}$
    & $E_{\mathcal W}(e_u(\mu),r\oplus 1)$ \\
\bottomrule
\end{tabular}
\end{center}
For each auxiliary graph compute $\mathcal P$ by the same rule and take
$\mathcal G=\mathcal W=\mathcal P$.  The three rows and the internal conditions still hold.
Every membership test uses only strict submasks, so these instructions
are a finite recursion.

\begin{lemma}[Local rules]\label{lem:local}
We have $\mathcal P\subseteq \mathcal G$, $F\in \mathcal G\setminus \mathcal P$, and $g(F)=1$.
The masks $H_0$, $H_1$, $H_2$, and $H_2^-$ are passive with values $0,2,2,1$,
respectively.  The following assertions hold for each input label $u$.
\begin{enumerate}
\item $o(F)\in \mathcal P$ has value zero.  Every internal follower of $F$
belongs to $\mathcal W$ and has value 0 or 2.
\item For $T=X_u$ or $Y_u$, we have $T\notin \mathcal P$, $T\ne F$, and
$\mathcal I(T)\cap \mathcal P$ contains masks of both values 0 and 2.  The output is
present and $o(T)\in \mathcal P$, with $g(o(X_u))=0$ and $g(o(Y_u))=3$.
\item Take $\delta\in\{0,2\}$ for $T=X_u$, and take $\delta=0$ for $T=Y_u$.
For each $\nu\in \mathcal I(T)$, excluding $Y_u$ when $T=X_u$,
we have $E_{\mathcal W}(\nu,1\oplus \delta)$.  After any available input deletion
$e_v(T)$, an internal move can reach a mask in $\mathcal W$ of value $\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
Number the bits by the vertex labels in
Figure~\ref{fig:sites}.  For each graph with $q$ vertices, run through
$\mu=0,\ldots,2^q-1$ in order.  Form $\mathcal I(\mu)$ by taking
$\mu-2^i-2^j$ for every edge $ij$ whose two bits are set.  Compute the
mex above, then apply the internal conditions and deletion tests to
set the three membership bits.  For auxiliary sites copy the passive bit into
both remaining columns after computing it.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Graph & Masks & $|\mathcal P|$ & $|\mathcal G|$ & $|\mathcal W|$ & $\max g$ \\
\midrule
$F$   & 131072 & 73669 & 79454 & 83811 & 6 \\
$H_0$ &   8192 &  6372 &  6372 &  6372 & 3 \\
$H_1$ &  32768 & 25396 & 25396 & 25396 & 3 \\
$H_2$ &  65536 & 50969 & 50969 & 50969 & 5 \\
\bottomrule
\end{tabular}
\end{center}
Testing $\mathcal P\setminus \mathcal G$ gives the empty set.  In table
order the full masks are $131071,8191,32767,65535$, and $H_2^-$ is
mask $49151$.  Of the 19 internal followers of $F$, 12 have value 0
and 7 have value 2.  All belong to $\mathcal W$.

Of 18 internal followers per $X$ mask ($131070,114687$), six are passive with values $0,0,0,0,0,2$.
Of 13 per $Y$ mask ($124926,114681$), five are passive with values $0,2,3,3,3$.

Testing assertion 3 uses the 17 nonpivot followers of each $X$, all 13
followers of each $Y$, and the remaining input of each of these four
masks.  All tests hold.

The four calculations cover $237{,}568$ masks in all.
The formal proof gives the classes as bit sets and checks the stated
conditions on them.  The equivalence between these bit operations and
the mask tests, including the mex defining $g$, is proved in the
\texttt{Cram.Sites} modules.  Thus the verification needs no assumption
about how the sets were found.
\end{proof}

\subsection{A value identity in the presence of wires}

For a network state $\boldsymbol\mu=(\mu_i)_i$, let $V(\boldsymbol\mu)$ denote its actual Grundy
value.  We repeatedly use two elementary facts.  First, if an option
of a position has value $z$, the position itself has value different
from $z$.  Second, for any $t<\bigoplus_i b_i$ one can lower a single
$b_i$ so the new XOR is $t$.  Indeed, let $\eta=t\oplus\bigoplus_i b_i$.
The highest set bit of $\eta$ is set in the old XOR.  Choose $i$
with that bit set in $b_i$ and replace $b_i$ by $b_i\oplus\eta$.

\begin{lemma}\label{lem:ground}
Suppose all masks are good, with the possible exception of one
designated site whose mask belongs to $\mathcal W$.  Then
$V(\boldsymbol\mu)=\bigoplus_i g(\mu_i)$.
\end{lemma}

\begin{proof}
Fix the class of every site, using $\mathcal W$ at the designated site if
there is one and $\mathcal G$ elsewhere.  Induct on the number of free vertices.
Write $z$ for the proposed XOR.  The second internal condition and the
XOR fact give every value less than $z$ by one internal move preserving
the assigned classes.  The first internal condition excludes $z$ for
every internal move.  Either the new XOR differs from $z$ and all
classes hold, or an internal reply restores the classes and the XOR
$z$.  Apply induction to the resulting position in each case.

For a wire move, the output deletion preserves its assigned class
and changes its contribution by XOR with $h\in\{1,3\}$.  If the
receiving site has class $\mathcal W$, the sending site has class $\mathcal G$ and
$h=1$, since wires have distinct ends.  The input test
gives $E_{\mathcal R}(e_u(\mu),g(\mu)\oplus h)$ at the receiver of class $\mathcal R$ with
old mask $\mu$.  The only contribution that would restore $z$ is
$g(\mu)\oplus h$.  The test gives either a different value immediately
or a reply restoring $z$, with the assigned classes in force.
Again induction excludes $z$ for the option.  This proves the mex
identity.
\end{proof}

\subsection{One active site}

Suppose site $a$ has a token mask and every other site is passive or
fresh.  Let $L$ be the set of fresh sites.  Consider directed vertex
Geography on the wires, with $a$ the current site and only sites in $L$
available to enter.  Encode its outcome by $D(a,L)\in\{0,2\}$, with 0 for a win
by the player to move and 2 for a loss.  Equivalently,
\begin{equation}\label{eq:sitegeo}
 D(a,L)=0\iff
 \exists\,a\xrightarrow{v}j,\quad j\in L,\quad
 D(j,L\setminus\{j\})=2 .
\end{equation}
On the wire graph each arc represents one move, so all signs in the
recurrence~\eqref{eq:signed-array} are 1.  Let $U$ consist of the
sites outside $L\cup\{a\}$, treating them as previously visited.
Then $D(a,L)=0$ exactly when
$W(a,U)$ is true.  A dead end has code 2.

Define the baseline by treating $a$ as fresh,
\[
 B=1\oplus\bigoplus_{i\ne a}g(\mu_i).
\]

\begin{lemma}[Simulation]\label{lem:simulation}
For $\mu_a=X_u$ take $\delta=D(a,L)$.  For $\mu_a=Y_u$ assume $D(a,L)=2$
and take $\delta=0$.  In both cases
\[
                     V(\boldsymbol\mu)=B\oplus \delta.
\]
\end{lemma}

\begin{proof}
We induct on the number of free vertices, proving the two assertions
together.  Put $z=B\oplus \delta$.  An internal move at $a$ that leaves a
passive mask of value $1\oplus h$ will be called a retirement with
change $h$.  By Lemma~\ref{lem:local}, the choices $h=1$ and $h=3$ are
always available.  After retirement all sites are good, so
Lemma~\ref{lem:ground} gives value $B\oplus h$.  When other moves
precede retirement, the same change is measured relative to the
contribution 1 reserved for $a$.

\smallskip
\noindent\emph{No option has value $z$.}
It suffices in each case to evaluate the option to a different value
or to exhibit a reply of value $z$.  When applying induction after a
reply we have deleted four vertices.  No hypothesis on the intermediate
position is necessary.

\smallskip
\noindent\textit{Internal moves away from $a$.}
At a passive site the first internal condition for $\mathcal P$ either gives
another passive mask of different value or permits a passive reply
of the original value.  In both cases $L$ is unchanged, so induction
applies with the same $\delta$.  At a fresh site the new mask belongs to
$\mathcal W$ and its contribution changes by $h\in\{1,3\}$.  Retire $a$
with change $h\oplus \delta\in\{1,3\}$.  Lemma~\ref{lem:ground}, with
the disturbed site designated, gives $B\oplus h\oplus h\oplus \delta=z$.

\smallskip
\noindent\textit{Wires leaving $a$.}
The output deletion leaves $a$ passive and changes its baseline
contribution by $c=1$ for $X_u$ or $c=2$ for $Y_u$.  At a passive
destination the input deletion leaves its value unchanged and its
mask passive.  This gives $B\oplus c\ne z$ by Lemma~\ref{lem:ground}.
A wire into input $p_v$ of a fresh site $j$ creates a token $X_v$.
Induction
gives
\[
 B\oplus c\oplus D(j,L\setminus\{j\}).
\]
For $X_u$ the change from $B$ is odd whereas $\delta$ is even.  For $Y_u$,
every available destination has code 0 by the recurrence~\eqref{eq:sitegeo}, so the
change is 2 whereas $\delta=0$.

\smallskip
\noindent\textit{Internal moves at $a$.}
For every internal follower $\nu$ other than the pivot result, use
$E_{\mathcal W}(\nu,1\oplus \delta)$ from
Lemma~\ref{lem:local}.  Applying Lemma~\ref{lem:ground} with $a$
designated either evaluates the option away from $z$ or evaluates a
reply at $z$.  For the pivot from $X_u$ to $Y_u$, if $D(a,L)=2$,
the induction hypothesis for $Y_u$ gives $B\ne z$.  If $D(a,L)=0$,
choose a fresh destination of code 2 in the recurrence~\eqref{eq:sitegeo}.  Answer
the pivot by playing this wire from $Y_u$.  Its output deletion has
change 2, and the new $X$ token has code 2.  Induction gives
$B\oplus2\oplus2=B=z$ for the reply.

\smallskip
\noindent\textit{Wires leaving any other site.}
The source becomes passive and its contribution changes by 1,
whether it was fresh or passive.  There are three possible destinations.
\begin{itemize}
\item If the destination is $a$, the local input rule for the token
gives an internal reply there leaving a mask in $\mathcal W$ of value $\delta$.
The changes at source and destination are $1$ and $1\oplus \delta$.
Lemma~\ref{lem:ground} gives $z$.
\item If the destination is passive, its contribution is unchanged
and it remains passive.  Retire $a$ with change $1\oplus \delta$ to
obtain $z$.
\item If the wire enters input $p_v$ of a fresh site $j$, it creates a
second token $X_v$.  Let $L'$ be the set of sites still fresh after the wire
move, and put $b=D(j,L')$.  This definition allows for the loss of
the source from the fresh set.  Retire the original token at $a$
with change $1\oplus \delta\oplus b\in\{1,3\}$.  Retirement preserves
$L'$, leaving just the token at $j$.  Induction gives the reply value
\[
 B\oplus 1\oplus(1\oplus \delta\oplus b)\oplus b=z.
\]
\end{itemize}

\noindent\emph{Every smaller value occurs.}
Take $t<z$.  Apply the XOR lowering fact to the contributions to $B$
and the additional summand $\delta$.  If the contribution lowered comes
from a passive site, the second internal condition for $\mathcal P$ realizes
the required decrease while preserving $L$.  Induction gives $t$.
If it comes from a fresh site or the reserved contribution at $a$,
the required decrease is from 1 to 0.  We realize $t=B\oplus \delta\oplus 1$
by retiring $a$ with change $\delta\oplus1$.  Finally, if $\delta$ is the
summand lowered, then $\delta=2$ and the mask at $a$ is $X_u$.  A decrease
to 1 is realized by retirement with change 1.  A decrease to 0 is
realized by the pivot, since the $Y_u$ assertion gives value $B$ by
induction.  This proves both parts of the mex computation.
\end{proof}

For example, a lone core has $B=g(F)=1$ and no wire moves.  The code
is 2, giving $g(X_u)=1\oplus2=3$ and $g(Y_u)=1\oplus0=1$.

For the reduction, start with every core fresh and every auxiliary site
passive.  If the XOR of the prescribed values is zero, deleting
$p_0$ at the starting core gives Cram value 0 for a Geography win
and 2 for a Geography loss.  The proof accounts for moves in every
site, including auxiliary sites with nonzero isolated value.

\FloatBarrier
\section{A connected realization by free squares}\label{sec:geometry}

Replace each occupied unit of Proposition~\ref{prop:array} by a
$208\times208$ square.  We need directed paths of the specified signs
and exactly the side contacts allowed by the Cram simulation.  We must
also tile the complement with dominoes.  Passive sites let us adjust
the checkerboard color counts and the baseline value while keeping
every site attached to the network.

\subsection{The data for one unit}

Use coordinates $0\leq x,y\leq207$, increasing east and north.
A request lists the east, north, west, and south sides in that order.
Each side is blank, an input $I$, or an output $O_b$ with $b\in\{0,1\}$.
The bit $b$ counts intermediate sites modulo two.  A request is
\emph{admissible} if its pair of input and output counts is one of
$(0,1)$, $(1,0)$, $(1,1)$, $(1,2)$, or $(2,1)$.

\paragraph{Directed paths.}
Each unit has a central site and one ordered list of sites, called an
arm, for each used side.  The lists are disjoint, have no repetitions,
and omit the center.  The center and arm sites all have prescribed mask
$F$.  The order on each arm is the direction of travel.  An input arm
runs from the boundary to the center and has even length.  An output
arm runs from the center to the boundary and has length congruent to
$b$ modulo two.  Arm length here counts just the listed sites.

Each arm site has a single successor.  It is the next site on the
list, except that the last site leads to the center on an input arm
and across the boundary on an output arm.  The center leads exactly
to the beginnings of its outgoing paths.  An empty list puts the
center itself at the boundary contact.

Each remaining site is a passive attachment.  It sends a wire to
the center or to a site on an arm.  This joins the attachment to the
network without allowing a directed path from a center to enter it.

\paragraph{Masks and balance.}
The library uses the following masks.  In the last row of the table
$H_2^-$ means $H_2$ with vertex 14 removed.
Let $\Delta$ count squares with $x+y$ even minus those with $x+y$ odd.
The column for $\Delta$ uses the actual placements in the library.
\[
\begin{array}{lrrr}
\toprule
\text{Mask} & \text{Size} & \Delta & g\\
\midrule
F       &17& 3&1\\
H_0     &13&-3&0\\
H_1     &15&-3&2\\
H_2     &16&-4&2\\
H_2^-   &15&-3&1\\
\bottomrule
\end{array}
\]
The baseline condition is $\bigoplus_i g(\mu_i)=0$ within each unit,
where $\mu_i$ are the prescribed masks in the table.  Only at the
unique start, the unit with no inputs, do we then change the center
from $F$ to $X_0$ by removing vertex 0.  This decreases $\Delta$ by one.
All subsequent geometric checks use the masks after this change.

Both starts in Figure~\ref{fig:unit} request only a south output
$O_0$.  In parts (a) and (b), respectively, the multiplicities in
table order are
\[
 (13,1,0,2,9) \qquad\text{and}\qquad (13,0,1,5,5).
\]
In each case the numbers of sites of values 1 and 2 are both even.
The 13 cores contribute $3\cdot13-1=38$ to the color difference after
the deletion.  The attachments contribute $-38$ in either case.
The two free sets have sizes 400 and 390.  This changes the residue
modulo four without changing the required path or baseline.
Color balance is only a necessary condition for tiling.  The construction
also provides the individual dominoes.

\begin{figure}[htb]
\centering
\includegraphics[width=.98\linewidth]{Starting_units.pdf}
\caption{The same south output for (a) even and (b) odd setup parity.
South points right.  Green marks the starting core, blue the other cores,
and orange the attached sites.  The arrow marks the only outgoing
contact.  Counts refer to this unit alone.}
\label{fig:unit}
\end{figure}

\paragraph{Physical contacts.}
A layout specifies the coordinates of the vertices of each site and
the wires $i\xrightarrow{u}j$.  A wire joins the exit of site $i$ to
entrance $p_u$ of a core site $j$.  Both endpoints must be present.
The coordinates of all present vertices must be in range and pairwise
distinct.  Their image is exactly the free set of the unit.
Its unordered side-adjacent pairs must equal the union of the induced
edges within the sites and the pairs specified by the internal wires.

The following coordinates specify the boundary contacts.
\[
\begin{array}{lcccc}
\toprule
 &\text{East}&\text{North}&\text{West}&\text{South}\\
\midrule
 I   &(207,103)&(103,207)&(0,104)&(104,0)\\
 O_b &(207,104)&(104,207)&(0,103)&(103,0)\\
\bottomrule
\end{array}
\]
A blank side has no free square.  An input side has exactly one,
the entrance $p_0$ of the first site on its path.  The designated
exit on an output side must be present at the indicated point.
Other free squares may lie on an output side.  In
Figure~\ref{fig:seam}, for instance, the output side has free
squares in rows 104 and 105.  Only the exit in row 104 faces a
free square on the input side.

\begin{figure}[htb]
\centering
\includegraphics[width=.96\linewidth]{Seam.pdf}
\caption{One seam between an east output $O_0$ and a west input $I$.
The view shows the last eight columns of one unit and the first eight
of its neighbor.  The vertical line marks the boundary between them.}
\label{fig:seam}
\end{figure}

\subsection{A finite certificate}

\begin{lemma}\label{lem:unitlibrary}
Every admissible request has a layout with the preceding properties.
For each request with no input there are two choices, with respectively
$0$ and $2$ free squares modulo four.  All other requests have
$0$ free squares modulo four.  In each case the complement in the
unit has a domino tiling.
\end{lemma}

\begin{proof}
This is a finite computation with explicit witnesses.  The table gives
the enumeration and the largest sizes observed in each class, including
both versions of each start.  The site count includes attachments.
\[
\begin{array}{rrrrrr}
\toprule
\text{Inputs}&\text{Outputs}&\text{Requests}&\text{Layouts}&
\text{Max.\ sites}&\text{Max.\ free}\\
\midrule
0&1& 8&16&27&432\\
1&0& 4& 4&30&480\\
1&1&24&24&54&864\\
1&2&48&48&86&1392\\
2&1&24&24&82&1320\\
\bottomrule
\end{array}
\]
For $a$ inputs and $c$ outputs the request count is
$\binom{4}{a}\binom{4-a}{c}2^c$.  The library contains 116 layouts
for the 108 requests, counting both layouts for each of the eight
possible starts.  The fifteen
\texttt{Strong/Examples} modules numbered 00 through 14 contain
the following data for records 0 through 115.

\begin{enumerate}
\item The first site, indexed by 0, is the center.  Each site has a
number $2^{17}\tau+\mu$ and a list of coordinates indexed by vertex.
The kind $\tau=0,1,2,3$ selects $F,H_0,H_1,H_2$, respectively, and
bit $k$ of $\mu$ indicates whether vertex $k$ is present in the
prescribed mask.  In particular, $H_2^-$ uses kind 3.
\item The field \texttt{arcs} lists triples $(i,j,u)$ for internal
wires $i\xrightarrow{u}j$.  The exit is vertex 7 of a core or
vertex 0 of an attachment.  The receiving core uses vertex 0 for
$u=0$ and vertex 14 for $u=1$.  The fields \texttt{arm} and
\texttt{tip} give the ordered lists and their boundary sites.
The field \texttt{input} selects $p_0$ at every boundary entrance.
The Booleans \texttt{false} and \texttt{true} encode 0 and 1.
\item The bit sets \texttt{live}, \texttt{h}, and \texttt{v} encode
the free squares $\mathcal M$, the left ends $\mathcal E$ of horizontal
dominoes, and the lower ends $\mathcal N$ of vertical dominoes.
Bit $209y+x$ represents $(x,y)$.  The unused column at $x=208$
separates consecutive rows.
\end{enumerate}

For each site in the record, list its outgoing neighbors from
the internal wires, adding a distinct symbol for each output at that
site.  Compare these lists with the prescribed successors of the
center and the arms.  Check the arm lengths and disjointness, the
masks, the wires from the attachments, and the exclusive-or of the
prescribed values.  At a start, remove vertex 0 of the center.

Enumerate all present vertices $(i,k)$, where $k$ is a vertex of
site $i$.  Check that their points are in range, are distinct, and
give exactly $\mathcal M$.  With $\&$ denoting bitwise intersection
and $\gg$ right shift, the two masks
\[
 \mathcal M\mathbin{\&}(\mathcal M\mathbin{\gg}1)
 \qquad\text{and}\qquad
 \mathcal M\mathbin{\&}(\mathcal M\mathbin{\gg}209)
\]
identify the left and lower ends of all horizontal and vertical
free pairs, respectively.  Build a second pair of masks from the
surviving site edges and the specified internal wires, checking
both endpoints and their unit distance.  Equality of the two pairs
of masks proves both inclusions for physical contacts.  Intersect
$\mathcal M$ with the four sides to test the boundary conditions.

Check that the number of present vertices is $2\cdot\texttt{par}$
modulo four.  Only a start can have $\texttt{par}=1$.  To verify the tiling, let
$\mathcal J=\sum_{y=0}^{207}\sum_{x=0}^{207}2^{209y+x}$.  Check
that the five masks
\begin{equation}\label{eq:partition}
 \mathcal M,\quad \mathcal E,\quad \mathcal E\ll 1,\quad
 \mathcal N,\quad \mathcal N\ll 209
\end{equation}
are pairwise disjoint and have bitwise union $\mathcal J$.
The left shifts ($\ll$) give the other ends of the dominoes.
All calculations use exact nonnegative integers.  A step beyond
the right edge sets a bit in the unused column.  A step above
the top sets a bit beyond $\mathcal J$.  The partition thus
excludes both overlap and protrusion.

In the \texttt{Strong/Board} and \texttt{Strong/Rim} modules,
Lean's proof checker evaluates the tests directly on the stored
data.  The theorem \texttt{Strong.available} checks coverage of all
admissible requests for either setup parity.  The proof depends
only on the witnesses and their checks.
\end{proof}

\paragraph{Finding the witnesses.}
The search used a small number of embeddings of $F$.  Two of them
illustrate how to align the ends of a path.  In coordinates along and
across the path, a straight copy advances the next input by $(8,0)$.
A shifted copy advances it by $(7,1)$ or $(7,-1)$.  To cover a
displacement $(u,v)$ using $a$ straight and $q$ shifted copies, solve
\[
 8a+7q=u,\qquad q\geq |v|,\qquad q\equiv v\pmod 2,
 \qquad a,q\geq 0.
\]
The conditions on $q$ permit $(q+v)/2$ positive shifts and
$(q-v)/2$ negative shifts.  The parity of $a+q$ must also match the
portion of the arm being filled.  Trying different orders of the
shifts leaves room for the attached sites.  We screened potential
attachments by the checkerboard counts of the regions left to tile,
then searched for a perfect matching of the complement by augmenting
paths.  These choices explain how to obtain candidates.  Only the finite
tests enter the proof of Lemma~\ref{lem:unitlibrary}.

\clearpage
\subsection{Assembly and evaluation}

\begin{proposition}\label{prop:realization}
For either choice at the start, the assembled free set is nonempty
and connected by side adjacency.  Its Cram value is $2$ if the
quantified formula is true and $0$ if it is false.
\end{proposition}

\begin{proof}
Place the unit of index $(i,j)$ by adding $(208i,208j)$ to all
of its local coordinates.  Distinct units have disjoint squares.
A contact between different units can occur only across a shared
side.  Proposition~\ref{prop:array} pairs each output with an input
on the opposite side of the neighboring unit and conversely.
By the boundary table the unique free point on the input side
faces exactly the specified exit.  This realizes the wire between
the two paths and excludes any additional contact across their seam.
Together with the internal checks, this gives a bijection preserving
adjacency in both directions between the present site vertices and
the free squares.  Deleting a pair of vertices restricts the
bijection to the remaining induced graphs.  Hence it preserves
all subsequent options and the exact Grundy value.

For connectivity, each allowed site mask, including $X_0$ and
$H_2^-$, induces a connected graph.  This can be checked directly
by marking vertex 1 and repeatedly marking every neighbor still
present.  In each of the six cases all present vertices are reached.
Every wire has present endpoints.  Ignoring direction, each arm
connects to its center and every attachment joins this connected
part.  The unit graph is connected by Proposition~\ref{prop:array},
so all these sites belong to one component.  It contains vertex 1
of the starting center.  Since the free set consists exactly of
the images of these vertices, this accounts for every free square.

It remains to evaluate Geography on the site network.
For a link from unit $x$ to unit $y$ with output $O_b$, concatenate
the output arm of $x$ and the input arm of $y$.  The resulting path
between the two centers has $k$ internal sites with $k\equiv b\pmod2$.
No internal site is a center.  The arms are disjoint within each unit,
and each used side belongs to just one link.  Consequently the internal
sites of distinct links are disjoint.

On arriving at the center of $x$, let $U$ be the previously visited
centers.  All internal sites on links out of centers outside $U$ are
still fresh.  Indeed the only links traversed so far leave members
of $U$, and a directed path from a center cannot enter an attachment.
The invariant holds initially and persists on each new arrival.

If $y\notin U\cup\{x\}$, the path consists of $k+1$ moves with no
choice after the first move.  The continuation at $y$ is therefore
negated exactly when $b=0$.  If $y\in U\cup\{x\}$, the final move is
unavailable and there are $k$ moves.  This path wins for the mover
exactly when $k$ is odd, including the convention that $k=0$ offers
no move.  This is precisely the effect of applying sign $1-b$ to the
value true at a visited destination.  Induction on the number of
unvisited centers now identifies the winner with the signed
recurrence~\eqref{eq:signed-array}.  At the starting center $a$,
with fresh set $L$, this gives
\[
             D(a,L)=0\quad\Longleftrightarrow\quad W(s,\varnothing).
\]
Every unit contributes zero to the baseline, including the start
when its center is counted as $F$.  The actual starting mask is
$X_0$, so Lemma~\ref{lem:simulation} gives Cram value
$B\oplus D(a,L)=D(a,L)$.  By Proposition~\ref{prop:array} this
value is 0 for a false formula and 2 for a true one.
\end{proof}

\FloatBarrier
\clearpage
\section{Reachability, setup parity, and size}\label{sec:setup}

\subsection{Covering the complement}

A panel has side $11\cdot208=2{,}288$.  The array of
Proposition~\ref{prop:array} thus occupies a rectangle of width
$2{,}288(2n+3)$ and height $2{,}288(n+m+2)$.  Put its lower left
corner at the origin of a square whose side is the sum of the
width and height,
\begin{equation}\label{eq:side}
                         N=2{,}288(3n+m+5).
\end{equation}
This single choice accommodates either orientation of the longer
dimension and makes the padding a union of whole units.

Use the local tiling of Lemma~\ref{lem:unitlibrary} in each occupied
unit.  Fill all unused units, including the padding, with horizontal
dominoes beginning at every even local $x$ in each row.  This adds
no free squares, so Proposition~\ref{prop:realization} still applies.
The local tilings together cover exactly the complement.  Since the
dominoes are disjoint, placing them in any order is legal.

\subsection{Choosing which player moves next}

Let $Z$ be the set of free squares in the supplied position and
$t$ the number of moves in any setup reaching it.  Every move covers
exactly two new squares, so
\[
                         2t=N^2-|Z|.
\]
Since $N$ is even, $N^2\equiv0\pmod4$.  Each nonstarting unit has
a multiple of four free squares, by the counts checked in
Lemma~\ref{lem:unitlibrary}.  At the unique start choose the version
with free count congruent to $2\pi$ modulo four.  Thus $|Z|\equiv2\pi
\pmod4$ and $t\equiv-\pi\equiv\pi\pmod2$.  This proves the parity
claim for all histories reaching this free set, including those
using another matching.  An even setup leaves the original first
player to move.  An odd setup leaves the second player to move.

\subsection{A connected order for the supplied dominoes}\label{sec:order}

An arbitrary order of disjoint placements can disconnect the remaining
free squares.  The following ordering argument uses only connectivity
of the initial and final regions.

\begin{lemma}[Connected setup]\label{lem:order}
Let $R$ be a finite connected region of squares, $Z\subseteq R$ a
nonempty connected set, and $\mathcal T$ a domino tiling of
$R\setminus Z$.  There is an ordering of $\mathcal T$ such that,
starting with $R$ free, every prefix of placements leaves a nonempty
connected set of free squares.
\end{lemma}
\begin{proof}
Start with $Z$ free and undo the setup.  If some domino remains, take
a path in $R$ from a free square to a covered square.  The first step
out of the current free set reaches one end of a remaining domino.
Lift that domino.  One exposed square touches the old free set and
its mate touches that square.  The enlarged free set is connected,
and the remaining dominoes tile its complement.  Continue until all
of $R$ is free.  Reversing the order of lifts gives the required
placements, passing through precisely the same free sets.
\end{proof}

\begin{figure}[htb]
\centering
\includegraphics[width=.90\linewidth]{Setup_order.pdf}
\caption{A connected setup on a $4\times4$ square.  From the empty
board in (a), place $C$, $B$, and $A$ as in (b), (c), and (d).
Placing $A$ and $B$ first would isolate the lower left pair until
$C$ covered it.}
\label{fig:order}
\end{figure}

Figure~\ref{fig:order} illustrates why the order matters.  To find
one such order, put all squares of $Z$ in a queue.  Remove a square
from the queue and examine its neighbors in $R$.  Whenever a
neighbor is still covered, lift its domino, record the lift, and
add both newly exposed squares to the queue.  Repeat until the
queue is empty.  No domino can remain, since otherwise a step
from the free region to a covered square would have been missed.

Each square enters the queue once and has at most four neighbors.
With direct access to the matching, the work, including reversing
the list of lifts, is linear in the board area.  The existence of
an order is the part formalized in Lean.

\subsection{The reduction as a map on words}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Fix a language $A$ in \PS{} and a parity $\pi$.  Reduce the input
word to a normalized formula $\Phi$ as in Section~\ref{sec:formula},
true exactly for words in $A$.  Lay out its array.  A panel depends only
on its location, the dimensions, and at most one literal occurrence
bit.  Within the panel a fixed lookup gives the request of each
unit.  Within the unit a second fixed lookup gives the free bit of
each square, using the chosen version at the start.  The finite
witnesses of Lemma~\ref{lem:unitlibrary} are constants independent
of the input.  The reduction does not solve a tiling problem on its
input.

Print the two unary dimensions followed by the $N^2$ free bits in
row-major order.  The variable and clause counts are bounded by
the length of the normalized formula encoding, which is polynomial
in the original input length.  The side length formula~\eqref{eq:side}
gives a polynomial bound on the output length.  Scanning the formula
anew for each output square still takes polynomial time.

The two direction maps are bitmaps of the same dimensions.  At each
covered square the first bit is 1 for a vertical domino and 0 for
a horizontal one.  The second is 1 if the mate has the larger
coordinate along that axis and 0 otherwise.  At a free square these
bits are ignored.  The partition~\eqref{eq:partition} and the blank
tiling ensure that each covered square points to a covered neighbor
which points back.  Both the board alone and the concatenation of
all three encodings can be printed in polynomial time.

Lemma~\ref{lem:order} applies to this matching with $R$ the full
square and $Z$ the free set of Proposition~\ref{prop:realization}.
All setups reaching $Z$ have parity $\pi$.  That proposition gives
value 2 for words in $A$ and 0 for all other words.  The board alone
thus gives the required many-one reduction.  The upper bound of
Section~\ref{sec:upper} completes the proof.
\end{proof}

\subsection{Two positions of equal size}

Consider the two sentences with prefix $\forall x_0\,\exists x_1$
and a single clause.  If the clause is $x_1$, the existential player
can satisfy it.  If the clause is $x_0$, the universal player can
falsify it.  With $n=2$ and $m=1$ the square has side $27{,}456$.
The following data come from placing the explicit layouts and
counting side adjacencies of the resulting free sets.

\begin{center}
\small
\begin{tabular}{@{}clrrrr@{}}
\toprule
Clause & Setup parity & Setup moves & Free squares & Legal moves & Value\\
\midrule
$x_1$ & Even & $376{,}775{,}548$ & $280{,}840$ & $307{,}399$ & 2\\
$x_0$ & Even & $376{,}775{,}548$ & $280{,}840$ & $307{,}399$ & 0\\
\addlinespace[3pt]
$x_1$ & Odd & $376{,}775{,}553$ & $280{,}830$ & $307{,}389$ & 2\\
$x_0$ & Odd & $376{,}775{,}553$ & $280{,}830$ & $307{,}389$ & 0\\
\bottomrule
\end{tabular}
\end{center}

For each setup parity, the two positions have the same number of
legal first moves but opposite outcomes.  The values follow from
Theorem~\ref{th:main}.  Counting moves uses only the fixed layouts
and the list of free squares.

\FloatBarrier
\clearpage
\section{Formal verification}\label{sec:formal}

\subsection{What the formal statements say}

The Lean~4 development~\cite{Lean} formalizes the construction and the
complexity result.  It checks the mathematical statements expressed in
its definitions.  The prose, illustrations, and correspondence between
those definitions and the intended game require separate review.

A short route through the source starts with the rules of play in
\lname{Cram/Restatement.lean}.  The theorem
\lname{RectangularCram.same\_language} identifies the direct winner
recursion with the bitmap language.  The definition
\lname{Strong.Restricted} in \lname{Strong/Reduction.lean} binds the
board and its two direction maps together.  The main conclusions are
in \lname{Strong/Main.lean} and \lname{Checks/ConnectedSetup.lean}.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.323\linewidth}>{\raggedright\arraybackslash}p{.632\linewidth}@{}}
\toprule
Result in the paper & Principal Lean declarations\\
\midrule
Theorem~\ref{th:main}, complexity and output
& \lname{Cram.Bitmap.membership}, \lname{Strong.reduction}, \lname{Strong.complete}, \lname{ConnectedSetup.reduction}\\[4pt]
Lemma~\ref{lem:array-compress}, forced paths &
\lname{Cram.SignedGame.Leg.value}, \lname{Cram.SignedGame.compress}\\[4pt]
Lemma~\ref{lem:array-cross}, crossing &
\lname{Cram.ArrayGame.through}\\[4pt]
Lemma~\ref{lem:array-read}, returns and scans &
\lname{Cram.ArrayGame.north}, \lname{Cram.ArrayGame.across}\\[4pt]
Proposition~\ref{prop:array}, panel array &
\lname{Cram.ArrayGame.matrix\_value}, \lname{Cram.Panels.design\_checked},
\lname{Cram.Panels.panel\_value}, \lname{Cram.Panels.pins\_connected}\\[4pt]
Lemma~\ref{lem:local}, local rules &
\lname{Cram.Sites.Aux.rules}, \lname{Cram.Sites.Aux.isolated\_value}\\[4pt]
Lemma~\ref{lem:ground}, value identity & \lname{Cram.ground}\\[4pt]
Lemma~\ref{lem:simulation}, simulation & \lname{Cram.simulation}\\[4pt]
Lemma~\ref{lem:unitlibrary}, layout library & \lname{Strong.available}\\[4pt]
Proposition~\ref{prop:realization}, connectivity and value & \lname{Strong.System.baseline\_zero}, \lname{Strong.Kit.game}\\[4pt]
Lemma~\ref{lem:order}, connected setup & \lname{ConnectedSetup.order}\\
\bottomrule
\end{tabular}
\end{center}

The formal source theorem \lname{Lax783278Proofs.signedCNF\_hard}
starts from polynomial-space machines.  The formal reduction composes
polynomial-time machine witnesses.  For membership it translates the
bitmap into an adjacency matrix with isolated vertices at blocked
squares and runs a polynomial-space machine for Arc Kayles.

The printer can produce the board alone or all three maps together.
The additional theorem \lname{ConnectedSetup.reduction} proves that
the matching admits the required order.  The time bound for the queue
algorithm that finds the order is a separate argument in Section~\ref{sec:order}.

\newpage
\subsection{Builds and independent checks}

The independent Lake build used Lean 4.33.0 and the official cache for
Mathlib~\cite{ML}.  It compiled all 284 supporting modules and 234
project modules from source.  Lean's \lname{leanchecker} then replayed
all 518 modules.  The additional connected-order proof was checked
separately.

The targeted replay for \lname{Strong.reduction} and
\lname{Strong.complete} started with external imports and no project
or supporting Lax modules.  The clean Lake build replayed 7,199
declarations, including 4,328 theorems, in 355 batches.  An earlier
command-line build replayed 7,235 declarations, including 4,364
theorems.  Elaboration settings can change the number of generated
helper theorems.  Both runs recovered the original conclusion types.
The companion archive preserves both transcripts.

The axiom reports for the principal conclusions list
\lname{propext}, \lname{Classical.choice}, and \lname{Quot.sound}.
An independent dependency traversal found no use of the 22 axioms
declared in the supporting concept files.  A separate statement,
\lname{ClaudeReading.claude\_reading}, derives the winner, value,
connectivity, matching, and parity guarantees from \lname{Strong.complete}
using independently written definitions.  The replays use Lean's own
kernel throughout.

\paragraph{Finite checks.}
The program \lname{site\_check.py} computes all 237,568 local states,
including the passive followers of both $Y$ masks.  Independent programs
reproduced the site tables, checked the 116 occupied layouts and
9,192 compatible ordered seams, and rebuilt 79 arrays from the
coordinate descriptions.  The 32 whole-board counts for the
one-clause matrices on two variables and both parities agreed with
the original calculations.

\paragraph{Contributions.}
Mark Steere selected the problem and directed the investigation.
GPT 6.3 Astra developed the construction, proofs, verification programs,
and manuscript with Steere's guidance.  Claude Fable 5.2 recomputed the site
tables, tested the value formula by exhaustive play on small networks,
audited an earlier construction, and independently rebuilt and audited
the Lean development.  The formal proof uses the classical complexity
and Arc Kayles libraries of \'Edouard Bonnet and the supporting
Geography development.  Source credits and revisions accompany the
Lean files.

\end{document}